\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1in,vmargin=0.80in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{signedlayers}{Signed layers of the differential module}
\newtheorem*{cyclicmodification}{Cyclic lattice modification}
\newtheorem*{oddpair}{Odd-pair kernel}
\DeclareMathOperator{\Frac}{Frac}
\hypersetup{pdftitle={Lifting the prescribed differential character of dihedral HKG covers},pdfauthor={Robert Barritz}}
\PaperTitle{Lifting the prescribed differential character of dihedral HKG covers}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{14 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(X\) be a dihedral Harbater--Katz--Gabber cover in odd characteristic \(p\), with cyclic wild subgroup of order \(p^s\) and upper jumps \(u_1,\ldots,u_s\). We construct a lift of its holomorphic differential representation over \(W(k)[\zeta_{p^s}]\). In characteristic zero each primitive \(p^j\)-th root occurs with multiplicity \((u_j-1)/2\), the value forced by a smooth lift of the curve with its $G$-action. The construction pairs signed Jordan blocks and uses the intermediate quotient curves to allocate the eigenvalues. It also lifts the filtration on differentials given by pullback from these quotients.
\end{abstract}
\PaperAssuranceStatus{The lattice, filtration and obstruction results are provisional. AI reviewers examined earlier drafts, and exact computations checked examples. The general proof still awaits qualified human examination or a complete computer check.}

\section{Introduction}
The genera of the cyclic quotients of a dihedral Harbater--Katz--Gabber (HKG) cover determine the differential character forced by a smooth lift of the curve with its $G$-action, by Dang and Vasiu's Theorem 13.4. Their Theorem 12.2 gives a free integral lift with zero wild-subgroup invariants for an HKG cover with injective tame action over a coefficient ring containing the requisite roots of unity \cite{dv}. We construct a lattice with the exact forced character for every dihedral HKG cover in odd characteristic.

Inverse eigenvalue pairs give even generic rank, so a single odd block cannot lift alone with the prescribed action. The quotient data balance the odd signs within each length band, between consecutive cutoffs $p^s-p^j$. Pairing within a band preserves the quotient tail counts: the blocks above each cutoff with their lengths shortened by that cutoff. These counts give the eigenvalue quotas. A cyclic lattice realizes each even block, and a kernel realizes each odd pair. The same quotient data identify the specialized filtration.

\begin{theorem}[Prescribed differential character]\label{thm:lattice}
Let $k$ be algebraically closed of odd characteristic $p$, let $s\geq1$, and let $G=D_{p^s}=H\rtimes\langle\sigma\rangle$, with $H=\langle\tau\rangle\cong C_{p^s}$, $\sigma^2=1$, and $\sigma\tau\sigma^{-1}=\tau^{-1}$. Let $X\to X/G$ be a Harbater--Katz--Gabber (HKG) cover with group $G$. Write $u_1<\cdots<u_s$ for the upper jumps of the completed cyclic extension $X\to X/H$ at its totally ramified point, using upper numbering for $H$. Its lower jumps are $l_1=u_1$ and $l_{i+1}=l_i+p^i(u_{i+1}-u_i)$. Set

\[
R=W(k)[\zeta_{p^s}],\qquad K=\operatorname{Frac}(R),\qquad
M_j=(u_j-1)/2.
\]

There exists an $R$-free $R[G]$-module $\mathcal L$ with $\mathcal L/\pi\mathcal L\simeq H^0(X,\Omega_X)$ as $k[G]$-modules, where $\pi=\zeta_{p^s}-1$. Its generic fiber satisfies

\[
\left.(\mathcal L\otimes_R K)\right|_H
\cong
\bigoplus_{j=1}^s
\left(K\otimes_{\mathbf Q}\mathbf Q(\zeta_{p^j})\right)^{\oplus M_j},
\]

where $\tau$ acts on the cyclotomic factor by multiplication by $\zeta_{p^j}$. In particular, the generic fiber has zero $H$-invariants, and each primitive $p^j$-th root occurs as a $\tau$-eigenvalue exactly $M_j$ times.
\end{theorem}

Known local lifting theorems apply to $D_p$ for odd $p$, to $D_9$, $D_{25}$ and $D_{27}$, and to additional jump families \cite[Theorem 1.2]{bw}\cite[Theorems 8.6--8.8]{obus}\cite[Theorem 1.3]{ddkot}. For the actions covered by these results, the associated HKG lift over a suitable coefficient extension already gives a lattice with the forced character. The construction here gives the prescribed lattice over $W(k)[\zeta_{p^s}]$ uniformly for dihedral HKG covers and identifies its cyclic quotient filtration.

Dang--Vasiu's Theorem 12.2 also applies outside the HKG setting when the tame factor has order two and the wild quotient $X/H$ is rational. We use their special-fiber formulas and adapt their lattice methods \cite[\S11 and \S7, Case 2 and Subcase 3.2]{dv}.

\section{Special-fiber blocks in the quotients}

A dihedral HKG cover is the quotient of a connected smooth projective curve by a faithful $G$-action, with $X/G\simeq\mathbf P^1_k$ and exactly two branch points. The inertia is all of $G$ at the wild point and a reflection subgroup at the tame point \cite[Definition 11.1]{dv}. The degree-two map $X/H\to X/G$ is tamely ramified at both points, so $X/H\simeq\mathbf P^1_k$ by Riemann--Hurwitz \cite[Lemma 11.2]{dv}.

Let $H_{s-j}$ be the unique subgroup of $H$ of order $p^{s-j}$, and set $Y_j=X/H_{s-j}$, $V_j=H^0(Y_j,\Omega_{Y_j})$, and $g_j=\dim_k V_j$, for $0\leq j\leq s$. Thus $Y_s=X$ and $g_0=0$. The action on $Y_j$ for $j\geq1$ factors through $G/H_{s-j}=D_{p^j}$ and has the HKG branching. The full inertia group at the wild point maps onto $D_{p^j}$. The reflection inertia at the tame point still has order two, since it intersects $H_{s-j}$ trivially. The degree-$p^j$ cyclic map $Y_j\to Y_0$ is ramified at just the totally ramified point. Its first $j$ upper jumps are those of $X\to Y_0$ by compatibility with quotients, hence its lower jumps are the first $j$ lower jumps $l_1,\ldots,l_j$ of $H$. The genus formula in Theorem 13.4(2) gives

\[
g_j-g_{j-1}=M_j p^{j-1}(p-1).
\]

This identity also follows by subtracting the Riemann--Hurwitz formulas for $Y_j$ and $Y_{j-1}$. By the conductor--different formula, the new characters of order $p^j$ each contribute $u_j+1$ to the different. There are $p^{j-1}(p-1)$ such characters. The subtraction gives $2(g_j-g_{j-1})=(u_j-1)p^{j-1}(p-1)$.

The upper jumps are odd \cite[Proposition 13.3]{dv}. The full inertia group fixes the wild point, so $\sigma$ acts on its completed local ring. Its derivative is $-1$: with derivative $+1$ the first nonzero higher coefficient would double in $\sigma^2$. Thus for any parameter $w$, the element $z=(w-\sigma(w))/2$ is a parameter with $\sigma(z)=-z$. Write $H(i)=\{h\in H:v_z(h(z)-z)\geq i+1\}$ for the lower ramification group at $i\geq1$. For $h\in H(i)$, write $h(z)=z+c_h z^{i+1}$ modulo $z^{i+2}$. The coefficient $c_h$ adds under composition and vanishes precisely on $H(i+1)$. The conjugate sends $z$ to $-\sigma(h(z))$, so its coefficient is $-(-1)^{i+1}c_h=(-1)^i c_h$. Inverting $h$ negates $c_h$. Since $\sigma h\sigma^{-1}=h^{-1}$, every nonzero quotient $H(i)/H(i+1)$ occurs at odd $i$. Thus all $l_j$ are odd. The upper jumps are integers by Hasse--Arf. The recurrence $l_{j+1}-l_j=p^j(u_{j+1}-u_j)$ gives the same parity for consecutive upper jumps, starting with $u_1=l_1$. In particular $M_j=(u_j-1)/2$ is an integer.

Let $U_{\varepsilon,b}$ denote the indecomposable block of length $b$ with $\sigma$-sign $\varepsilon\in\{+1,-1\}$ on its one-dimensional $H$-socle. The $\tau-1$ action on this block has one Jordan block. The signs from the socle up alternate because inversion sends $\tau-1$ to $-(\tau-1)$ modulo $(\tau-1)^2$. In particular, taking the quotient by its unique submodule of length $a<b$ gives $U_{(-1)^a\varepsilon,b-a}$. We use the indecomposable classification and the multiplicity formulas in Dang--Vasiu, Introduction and \S{}11. \cite{dv}

For $0\leq t<p^j$, write $t=\sum_{i=1}^j \delta_i p^{i-1}$ in base $p$, and put

\[
N_{j,t}=\sum_{i=1}^j p^{j-i}\bigl(p-1+(p-1-\delta_i)l_i\bigr),
\qquad d_{j,t}=\left\lfloor N_{j,t}/p^j\right\rfloor .
\]

Set $d_{j,p^j}=0$. Define

\[
q_+(d)=\max(0,\lfloor(d-1)/2\rfloor),
\qquad
q_-(d)=\max(0,\lceil(d-1)/2\rceil).
\]

Apply Bleher--Chinburg--Kontogeorgis to $Y_j\to Y_0$. Their inertia subgroup $I$ is $H/H_{s-j}$, generated by the image of $\tau$, and their filtration index is our $t$. The tame conjugation character is the sign, so their twist $S_{\chi^{-t}}$ is $\mathrm{sgn}^{\,t}$. At the unique ramified point the inertia is all of $I$, and their lower jump $b_{i-1}$ and digit $a_{i,t}$ are $l_i$ and $\delta_i$. Their different formula (4.15) and local coefficient (4.18) therefore give the divisor $d_{j,t}\infty$. Proposition~4.1(iii) identifies the equivariant sheaf layer, and Lemma~4.2 identifies its global sections with the quotient of the global $\ker N^t$ filtration \cite{bck}. See Dang--Vasiu \cite[(41)--(43)]{dv} for the dihedral specialization.

\begin{signedlayers}
For a dihedral HKG quotient $Y_j$ with $1\leq j\leq s$, put $N=\tau-1$ on $V_j$ and let $\mathrm{sgn}$ be the reflection sign character. There is an isomorphism of $k[\langle\sigma\rangle]$-modules
\[
(\ker N^{t+1}/\ker N^t)\otimes\mathrm{sgn}^{\,t}
\;\cong\;H^0(Y_0,\Omega_{Y_0}(d_{j,t}\infty))
\qquad(0\leq t<p^j).
\]
On the right, $\sigma$ acts by pullback and the divisor is supported at the wild branch point $\infty$ of $Y_j\to Y_0$.
\end{signedlayers}

On the underlying layer, apply $N^t$ to a representative. This gives an injection into $\ker N=V_j^H$. Each differential in the image descends to a rational differential on $Y_0$ by the separable quotient map. The sheaf and global section identifications give the stated descended image. Since $\sigma N^t\sigma^{-1}=(-1)^t\tau^{-t}N^t$ and $\tau$ acts trivially on $\ker N$, the layer map intertwines the reflection actions after twisting by $\mathrm{sgn}^{\,t}$. On $Y_0$ choose a coordinate $x$ with pole at $\infty$ and $\sigma(x)=-x$. For $d=d_{j,t}\ge2$, the basis $x^i\,dx$, $0\le i\le d-2$, has signs $(-1)^{i+1}$. Its positive and negative dimensions are $q_+(d)$ and $q_-(d)$, respectively. For $d\le1$ both dimensions are zero.

A block with socle sign $\varepsilon$ and length $b>t$ contributes sign $(-1)^t\varepsilon$ to $\ker N^{t+1}/\ker N^t$. The twist restores $\varepsilon$. Thus $q_\varepsilon(d_{j,t})$ counts blocks of socle sign $\varepsilon$ and length greater than $t$. Subtracting consecutive counts gives multiplicity $q_\varepsilon(d_{j,b-1})-q_\varepsilon(d_{j,b})$ for $U_{\varepsilon,b}$ \cite[Corollary 19, arXiv v4]{kt}\cite[(45), (46), (48)]{dv}. The all-$(p-1)$ digits give $d_{j,p^j-1}=0$, so $V_j$ has no block of length $p^j$. The explicit-cover computations in Section~\ref{sec:assurance} check the resulting signed counts in examples with $s\leq2$.

For each $j$ put $B_j=p^s-p^j$. If $1\leq j\leq s$ and $0\leq t<p^j$, the base-$p$ digits of $B_j+t$ consist of those of $t$ in the first $j$ positions and $p-1$ in all higher positions. Thus

\[
N_{s,B_j+t}=p^{s-j}N_{j,t}+p^{s-j}-1,
\qquad d_{s,B_j+t}=d_{j,t}.
\]

For the floor identity, if $N_{j,t}=ap^j+r$ with $0\leq r<p^j$, the remainder upstairs is $p^{s-j}(r+1)-1$, between $0$ and $p^s-1$. At $t=p^j$ both $d$'s are zero by the endpoint convention. Taking differences shows that the blocks in $V_s$ of length $b>B_j$, shortened by $B_j$ and keeping their socle signs, give exactly the list of blocks in $V_j$. For $j=0$ the same list is empty because $B_0=p^s-1$.

Each $V_j$ has equally many odd blocks of each socle sign. This follows from the constant tame character of an HKG differential module in Theorem 12.1. It also follows from the geometry of the involution. For $j\geq1$, $\sigma$ induces a nontrivial involution on $Y_0$ with two fixed points. One is the unique branch point of $Y_j\to Y_0$, whose unique preimage is fixed. Above the other point the fiber is a torsor for $C_{p^j}$. In additive coordinates the relation $\sigma\tau\sigma^{-1}=\tau^{-1}$ makes the action there $a\mapsto c-a$ for some $c$. This has one fixed point since $2$ is invertible modulo $p^j$. Every fixed point upstairs lies over one of these two fibers. Tame Riemann--Hurwitz then gives $g_j=2g(Y_j/\langle\sigma\rangle)$. The invariant differentials are the pullbacks from the quotient, so the two $\sigma$-eigenspaces have equal dimension. Each even block contributes equally to the two dimensions, while each odd block contributes one extra dimension to the eigenspace of its socle sign. Since all $B_j$ are even, shortening by $B_j$ preserves oddness. Subtracting consecutive tail counts proves that for each $j=1,\ldots,s$ the blocks with $B_j<b\leq B_{j-1}$ have equally many odd blocks of either sign. \cite{dv}

\section{Assigning inverse pairs of eigenvalues}

In the prescribed generic action, $\sigma$ exchanges the eigenspaces for $\zeta$ and $\zeta^{-1}$. These are distinct for every nontrivial root of odd order, so their equal dimensions give an even rank. A single odd block therefore cannot lift on its own with zero generic $H$-invariants. The equal counts of opposite-sign odd blocks in each band allow us to pair them while preserving the tail counts at every cutoff.

Pair the odd blocks in each band $B_j<b\leq B_{j-1}$ with opposite socle signs. Associate an integer row size $b/2$ to an even block of length $b$. For a pair of odd lengths $b,c$, use two rows of sizes $(\max(b,c)+1)/2$ and $(\min(b,c)-1)/2$, allowing a zero second row. Write $r$ for the size of a row and $\kappa_j=B_j/2$. No odd pair crosses any of the cutoffs $B_j$, and those cutoffs are even. Thus an even block of length $b$ contributes $(b-B_j)_+/2$ to $\sum_{\rm rows}(r-\kappa_j)_+$, where $x_+=\max(x,0)$. An odd pair contributes $((b-B_j)_++(c-B_j)_+)/2$, since the two roundings cancel if both lengths are above $B_j$, and both rows are at most $\kappa_j$ otherwise. The shortened-block identity gives

\begin{equation}\label{eq:row-excess}
\sum_{\rm rows}(r-\kappa_j)_+=g_j/2 \qquad(0\leq j\leq s).
\end{equation}

The nontrivial $p^s$-th roots of unity partition into unordered pairs $\{\zeta,\zeta^{-1}\}$. At order $p^j$ there are $Q_j=p^{j-1}(p-1)/2=\kappa_{j-1}-\kappa_j$ available labels, and each must be used $M_j$ times. The difference of the row excesses in \eqref{eq:row-excess} gives this quota. Assign to each row $r$ a number of distinct pairs from this set equal to

\[
a_j(r)=\min\{Q_j,(r-\kappa_j)_+\}=(r-\kappa_j)_+-(r-\kappa_{j-1})_+.
\]

Every row size is at most $\kappa_0=(p^s-1)/2$. Even block lengths are at most $p^s-1$, and odd block lengths are at most $p^s-2$, since the length $p^s$ does not occur. Since $\kappa_s=0$, summing over $j$ gives $\sum_j a_j(r)=r$. At order level $j$ the sum over all rows is $(g_j-g_{j-1})/2=M_jQ_j$. List the $Q_j$ labels cyclically, and for each row assign its next $a_j(r)$ labels, resuming where the preceding row ended. The bound $a_j(r)\leq Q_j$ gives distinct labels in each row. The total is an exact multiple of $Q_j$, so every label is used $M_j$ times.

\section{Lattices for the assigned sets}

The ring $R$ is a complete discrete valuation ring with residue field $k$. Indeed, $\Phi_{p^s}(1+T)$ is Eisenstein at $p$ over $W(k)$, so $\pi=\zeta_{p^s}-1$ is a uniformizer and all $p^s$-th roots of unity reduce to $1$. All lattices below are finite free $R$-modules.

For a nonempty set $S$ of inverse pairs define

\[
f_S(T)=\prod_{\{\zeta,\zeta^{-1}\}\in S}(T-\zeta)(T-\zeta^{-1}),\qquad
C(S,\varepsilon)=R[T,T^{-1}]/(f_S).
\]

Let $\tau$ act by multiplication by $T$ and let $\sigma$ act by $-\varepsilon$ times the substitution $T\mapsto T^{-1}$. The polynomial has unit constant term, and the set of roots is inversion-stable, so both actions are defined. The roots are distinct and satisfy $T^{p^s}=1$, which gives $f_S\mid T^{p^s}-1$ by monic division. The actions satisfy the dihedral relations. The rank is $2|S|$, and the generic eigenvalues are the roots used in $f_S$, each once. The reduction is $U_{\varepsilon,2|S|}$, since $f_S\bmod\pi=(T-1)^{2|S|}$ and inversion acts on the socle generator $(T-1)^{2|S|-1}$ with sign $-1$ before multiplying by $-\varepsilon$. This supplies each even block with its assigned set.

\begin{cyclicmodification}
For $C=C(S,\varepsilon)$ of rank $d=2|S|$ and $0<a<d$, the inverse image in $C$ of its length-$a$ special-fiber socle segment is a $G$-stable lattice $C'$. It has the same generic fiber as $C$ and reduces to $U_{\varepsilon,a}\oplus U_{(-1)^a\varepsilon,d-a}$.
\end{cyclicmodification}

Let $L_a$ be the intersection of $C$ with the $K$-span of any $a$ of its distinct $\tau$-eigenlines. This is a saturated $R[H]$-sublattice of rank $a$. The chosen eigenline span need only be $H$-stable. By saturation, $\overline{L_a}$ injects into $C/\pi C$ as the unique $H$-submodule of dimension $a$. Because $\sigma$ normalizes $H$, it preserves that submodule. Its full inverse image $C'=L_a+\pi C$ is therefore $G$-stable and independent of the chosen eigenlines. Since $\tau$ preserves $L_a$, its matrix in a basis of $C$ extending a basis of $L_a$ has zero lower-left block. For a basis of $C'$, scale the complementary basis vectors by $\pi$. In these bases the matrices of $\tau$ are
\[
\begin{pmatrix} X&Y\\0&Z\end{pmatrix}\quad\text{on }C,\qquad
\begin{pmatrix} X&\pi Y\\0&Z\end{pmatrix}\quad\text{on }C'.
\]
The second matrix is block diagonal modulo $\pi$, so the sequence

\[
0\longrightarrow (C/\pi C)/\overline{L_a}
\longrightarrow C'/\pi C'
\longrightarrow \overline{L_a}\longrightarrow 0
\]

splits as $k[H]$-modules. The left map is induced by multiplication by $\pi$, and the right map by reduction inside $C$, so both are $G$-linear. Averaging an $H$-linear section with its conjugate by $\sigma$ gives a $G$-linear section. The socle signs of the two summands follow from the alternating signs of $C/\pi C$. Since $\pi C\subset C'\subset C$, the generic fibers coincide \cite[\S7, Case 2]{dv}.

\begin{oddpair}
Given paired odd blocks $U_{\varepsilon,b}$ and $U_{-\varepsilon,c}$, let $S_1,S_2$ be the assigned sets of sizes $(\max(b,c)+1)/2$ and $(\min(b,c)-1)/2$. There is an integral lattice reducing to the two blocks whose generic character uses each root once for each row in which its inverse pair occurs.
\end{oddpair}

Dang--Vasiu embed long blocks in larger cyclic blocks, lift the complementary quotient and take a kernel \cite[\S7, Subcase 3.2]{dv}. Here the two assigned rows determine the ambient spectrum by their union and the quotient spectrum by their symmetric difference. This keeps both copies of each shared eigenvalue. Put $\mathcal U=S_1\cup S_2$, $n=|\mathcal U|$, and $e=|S_1\cap S_2|$. Then $2n\geq\max(b,c)+1$ and $n+e=(b+c)/2$. Take $A=C(\mathcal U,\varepsilon)\oplus C(\mathcal U,-\varepsilon)$. Quotient the reduction by the length-$b$ socle segment of the first summand and the length-$c$ segment of the second. The quotient is $U_{-\varepsilon,2n-b}\oplus U_{\varepsilon,2n-c}$. Both lengths are positive and odd and sum to $2(n-e)$. Set $S_\Delta=\mathcal U\setminus(S_1\cap S_2)$, of size $n-e$. Modify $C(S_\Delta,-\varepsilon)$ at $a=2n-b$. Here $0<a<2(n-e)$ because the other length is $2(n-e)-a=b-2e=2n-c>0$. Since $a$ is odd, the resulting lattice $D$ reduces to the two stated quotient blocks. Each root from $S_\Delta$ occurs once on its generic fiber. The divisibility $f_{S_\Delta}\mid f_{\mathcal U}$ gives $f_{\mathcal U}(\tau)D=0$.

The quotient of $\overline A$ by the two socle segments and $\overline D$ both have signed blocks $U_{-\varepsilon,2n-b}\oplus U_{\varepsilon,2n-c}$. The classification by length and socle sign therefore gives a $k[G]$-isomorphism between them \cite[Introduction, (2)--(3)]{dv}. Compose it with the quotient map to obtain $q:\overline A\to\overline D$. In each cyclic source summand, lift the image of the generator to define an $R[H]$-linear map $\phi:A\to D$, since $f_{\mathcal U}(\tau)$ annihilates $D$. With $\sigma_A$ and $\sigma_D$ the reflection actions, put
\[
\phi_G=\tfrac12(\phi+\sigma_D\phi\sigma_A^{-1}).
\]
The conjugate is $H$-linear since $\sigma$ normalizes $H$. Both terms reduce to $q$ by its $G$-linearity. Since $2$ is a unit, the average still reduces to $q$, and is fixed by conjugation, hence $G$-linear. Nakayama's lemma gives surjectivity. Write
\[
0\longrightarrow J\longrightarrow A\longrightarrow D\longrightarrow 0.
\]
Here $J$ is free over $R$. Freeness of $D$ preserves exactness on reduction, so $\overline J$ consists of the desired socle segments. Subtraction in the generic fiber gives
\[
\begin{array}{c|ccc}
 & A & D & J\\\hline
\text{rank} & 4n & 2(n-e) & b+c\\
\text{multiplicity per root from }S_\Delta & 2 & 1 & 1\\
\text{multiplicity per root from }S_1\cap S_2 & 2 & 0 & 2
\end{array}
\]

Take $\mathcal L$ to be the direct sum of the even-block lattices and the odd-pair kernels. Their reductions supply exactly the signed indecomposable multiplicities of $V_s$, so $\mathcal L/\pi\mathcal L\simeq V_s$ by the classification and uniqueness of indecomposable decomposition. The calculation holds for $s=1$, with a single band and order level. If $u_1=1$, the first order level has zero usage, and if the full space is zero the empty sum gives the zero lattice. Over $K$ the cyclic action is split semisimple. The prescribed multiplicities identify its restriction to $H$ with the stated scalar extension of the rational cyclotomic module. In fact the full dihedral generic representation descends to $\mathbf Q$: on each primitive-root inverse pair $\sigma$ exchanges the two eigenspaces, and its square is $1$. On each pair, a basis of one eigenspace and its $\sigma$-image put the reflection in exchange form. For a fixed order $p^j$, the sum over all primitive inverse pairs has the same action as the scalar extension of $M_j$ copies of $\mathbf Q(\zeta_{p^j})$, with $\tau$ acting by multiplication and $\sigma$ by inversion. Taking the sum over orders gives the asserted rational descent.

Dang--Vasiu's Corollary 12.3 concerns a faithful action of $G=C_{p^s}\rtimes_\chi C_m$ in odd characteristic, with $\chi$ injective, $m$ even and $X/H\simeq\mathbf P^1_k$. Fix the normalization of $W(k)$ in a finite extension of its fraction field, with residue field $k$. If there is no free integral lift of $H^0(X,\Omega_X)$ with zero $H$-invariants and rational generic $H$-representation, then there is no smooth lift of the action over that ring. Rationality means scalar extension of a representation over $\mathbf Q$ \cite[Definition 3.1 and Corollary 12.3]{dv}. Dang and Vasiu ask in their introduction when this obstruction vanishes, including whether it vanishes whenever the KGB obstruction does.

\begin{proposition}\label{prop:obstruction}
For every dihedral HKG cover in odd characteristic, the obstruction of Corollary 12.3 vanishes over $W(k)[\zeta_{p^s}]$ and over every normalization of $W(k)$ in a finite extension of $\Frac(W(k))$ containing that ring. In particular this holds for the HKG cover attached to a faithful local $D_{p^s}$-action.
\end{proposition}
Indeed, inversion is injective as an action of $C_2$ on $H$, the HKG quotient $X/H$ is rational, and Theorem~\ref{thm:lattice} gives the required lattice over $R$. Extending scalars to any such normalization preserves the free lattice and its reduction over $k$. On the generic fiber it preserves the cyclotomic character and zero $H$-invariants. The local assertion uses the HKG correspondence \cite[Theorem 11.3]{dv}. The KGB obstruction also vanishes for every faithful local $D_{p^s}$-action \cite[Theorem 1.2(2)]{cgh}. Thus on these coefficient rings the proposition gives an affirmative dihedral case of Dang and Vasiu's question.

\paragraph{The $D_{125}$ example.}
Kontogeorgis--Terezakis use Criterion~6 to argue that the cover with lower jumps $(9,189,4689)$, upper jumps $(9,45,225)$ and genus $11656$ cannot lift \cite[Theorem 5, Criterion 6 and \S5.1, arXiv v4]{kt}. The odd blocks above length $120$ are $U_{+,121},U_{-,121},U_{+,123},U_{-,123}$. Under the bound $b+c\leq125$, the length-$123$ blocks would use the unique opposite-sign length-$1$ blocks. That leaves one length-$3$ block for the two length-$121$ blocks. Our construction pairs the two signs at each of lengths $121$ and $123$, giving kernels of ranks $242$ and $246$ with zero generic $H$-invariants. Theorem~\ref{thm:lattice} gives the forced character on the full module. Dang--Vasiu identify the failure of the last sentence of Theorem~5, which is used to deduce the bound in Criterion~6, and lift this same differential module with zero generic $H$-invariants \cite[Example 1.9 and Example 14.5]{dv}. These representation lifts leave the existence of a smooth lift of the cover with its action open here.

\clearpage
\section{An example at order nine}
Take $p=3$ and upper jumps $(5,17)$. The lower jumps are $(5,41)$, and the divisor degrees at level two are
\[
(d_{2,t})_{t=0}^{8}=(13,11,10,8,7,5,4,2,0).
\]
The genera are $g_1=4$ and $g_2=52$ \cite[Example 11.8]{dv}. At indices $3,4$ the degrees $8,7$ give $(q_+,q_-)=(3,4),(3,3)$. Their difference $(0,1)$ gives one negative length-four block. This agrees with Dang--Vasiu \cite[Example 11.8, printed p.~43]{dv} and the explicit-cover computation in \nolinkurl{reviews/final-cycle/asw_check.py} in the support. The row cutoffs are $(\kappa_0,\kappa_1,\kappa_2)=(4,3,0)$, with $(Q_1,Q_2)=(1,3)$ and $(M_1,M_2)=(2,8)$.

Pairing across $B_1=6$ gives two $(5,7)$ pairs with rows $(4,2),(4,2)$ in place of the rows $(3,2),(4,3)$ for $(5,5),(7,7)$. Including the length-eight even block, which contributes $1$ above $\kappa_1=3$, the crossed pairing gives total excess $1+2=3$. The within-band pairing gives $1+1=g_1/2=2$ in \eqref{eq:row-excess}.

Write $\alpha$ for the order-three pair and $\beta_1,\beta_2,\beta_3$ for the order-nine pairs. Deal labels in this order within each level. The allocation below uses the even blocks first, then equal-length opposite-sign odd pairs.\nopagebreak
\[
\begin{array}{c|c|l}
\text{Block or pair} & \text{Row sizes} & \text{Assigned pairs}\\\hline
U_{+,2} & 1 & \{\beta_1\}\\
U_{-,4} & 2 & \{\beta_2,\beta_3\}\\
U_{+,6} & 3 & \{\beta_1,\beta_2,\beta_3\}\\
U_{-,8} & 4 & \{\alpha,\beta_1,\beta_2,\beta_3\}\\
(1,1) & 1,0 & \{\beta_1\},\ \varnothing\\
(3,3) & 2,1 & \{\beta_2,\beta_3\},\ \{\beta_1\}\\
(5,5) & 3,2 & \{\beta_1,\beta_2,\beta_3\},\ \{\beta_2,\beta_3\}\\
(7,7) & 4,3 & \{\alpha,\beta_1,\beta_2,\beta_3\},\ \{\beta_1,\beta_2,\beta_3\}
\end{array}
\]
The order-three pair occurs twice and each order-nine pair occurs eight times. The even block $U_{+,2}$ uses the single cyclic lattice $C(\{\beta_1\},+1)$.

For the $(3,3)$ pair the row sets are disjoint. The two cyclic sources each have rank six and use all three order-nine pairs. The target uses the same three pairs once and is modified at $a=3$ to give the opposite-sign length-three quotient blocks. The rank-six kernel has the desired two length-three blocks and uses each pair once. For $(1,1)$ the second row is empty. There are two rank-two sources and a rank-two target split at $a=1$, all on $\beta_1$. The rank-two kernel uses $\beta_1$ once. For $(7,7)$ the target uses only $\alpha$ and splits at $a=1$. The rank-fourteen kernel uses $\alpha$ once and each shared order-nine pair twice.

\section{Compatibility with the quotient filtration}\label{sec:filtration}

\begin{proposition}\label{prop:filtration}
For $0\le j\le s$, let $E_{\le j}$ be the generic sum of eigenspaces of order dividing $p^j$, and put $\mathcal F_j=\mathcal L\cap E_{\le j}=\mathcal L^{H_{s-j}}$. These nested saturated $R[G]$-sublattices have rank $g_j$. Their reductions in $V_s$ are the pullbacks of $H^0(Y_j,\Omega_{Y_j})$.
\end{proposition}
\paragraph{Lattice comparison.} The fixed-lattice equality follows from the action of $H_{s-j}$ on the generic eigenlines. The multiplicities give rank $g_j$, and inversion preserves eigenvalue order, so $\mathcal F_j$ is $G$-stable. Write $N=\tau-1$ on $V_s$ and define
\[
P_j(T)=\prod_{h=j+1}^s\Phi_{p^h}(T)
      =\sum_{a=0}^{p^{s-j}-1}T^{a p^j},
\qquad \overline P_j(T)=(T-1)^{B_j}.
\]
Fix a $k[G]$-isomorphism $\mathcal L/\pi\mathcal L\simeq V_s$. Write $\overline{\mathcal F_j}$ for the image of $\mathcal F_j/\pi\mathcal F_j$ in $V_s$ under this identification. Saturation makes the image have dimension $g_j$. The generic image of $P_j(\tau)$ lies in $E_{\le j}$, so the reduced operator has image contained in $\overline{\mathcal F_j}$. Its dimension is also $g_j$ by the shortened-block identity. Thus
\[
\overline{\mathcal F_j}=\operatorname{im}(N^{B_j}).
\]
The operator image is preserved by every $k[G]$-automorphism of $V_s$, so this subspace is independent of the chosen identification. In the order-nine example at $j=1$ it has dimension $4$. The full space of $H_1$-invariants is $\ker N^3$, of dimension $31$ by summing $\min(b,3)$ over the blocks.

\paragraph{Differential-trace comparison.} This comparison takes place on $V_s$. There $\overline P_j(\tau)$ is the subgroup trace. Write $\rho_j:X\to Y_j$ for the quotient map. If the base parameter is $t=F(z)$ in an upstairs parameter $z$, then $a(z)\,dz=(a(z)/F'(z))\,dt$. The coefficient lies in the inverse different, generated by $1/F'(z)$. Its field trace is integral by trace duality \cite{stacks}. Thus the differential trace is regular downstairs. Pullback of the differential trace is the subgroup sum on rational differentials. The trace image lies in $\rho_j^*V_j$, which has dimension $g_j$ by separability. Since the trace image also has dimension $g_j$ by the shortened-block identity, we have
\[
\operatorname{im}(N^{B_j})=\rho_j^*V_j.
\]
This is the pullback filtration considered by Dang and Vasiu \cite[Remark 13.6(3)]{dv}.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\noindent\textbf{Scope and further directions.} Smooth lifting of the curve with its group action remains open in general.

\noindent\textbf{Research standard, status and verification.} Theorem~\ref{thm:lattice} and Propositions~\ref{prop:obstruction} and~\ref{prop:filtration} are candidates under the author's published research and verification protocol, the \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), v2.6, editorial edition~2 \cite{aimr}. The general proof uses the cited signed layers, character calculation and trace duality. The report below maps the premises and evidence for each claim.

\noindent\textbf{AI assistance and actual human assessment.} Codex (OpenAI) assisted with proof development, source checks, computation and writing. Claude (Anthropic) and GPT (OpenAI) provided adversarial reviews of earlier drafts at the scopes recorded in the report. Robert Barritz directed the work and takes responsibility for release and corrections. Qualified human examination of the proof remains undocumented.

\noindent\textbf{Tools and computational resources.} Python standard-library programs use exact arithmetic to test examples of signed blocks, allocation and lattice construction. The replay runs offline.

\noindent\textbf{Reproducibility and supporting material.} The \nolinkurl{WRCL_Dihedral_Support_V1.zip} archive contains \texttt{README.md} with replay commands. The \emph{Verification and Reproducibility Report} is at \nolinkurl{Verification-and-Reproducibility-Report.md}.

\noindent\textbf{Reuse and declarations.} Robert Barritz's original material is offered under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}. Third-party material retains its applicable rights. See \texttt{RIGHTS.md}.

\noindent\textbf{Corrections.} Report the affected edition and statement at \url{https://tally.so/r/XxVr7O}. Released editions are preserved, with substantive corrections linked to the affected versions.

\end{document}